\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,geometry,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\sm}{\setminus}
\title{Spanning trees with prescribed odd vertices\\ under Ore's condition}
\author{Zackary Loevseth\\[2pt]\small Independent researcher, Los Angeles, CA, USA}
\date{December 2026}
\begin{document}\maketitle
\begin{abstract}
Let $G$ be a graph on $n$ vertices in which any two distinct nonadjacent vertices have degree sum at least $n+1$. We prove that for every nonempty set $S$ of vertices of even size, $G$ has a spanning tree in which the vertices of $S$ have degree one or three and all other vertices have degree two. Wang and Wu proved this when every two vertices of $S$ satisfy the degree condition as well, and asked whether that is needed. A proof that it is not needed was made public by the GitHub user ishanpakuwal on 26 December 2026. We give a different one, found independently, that does not rest on other results and has been verified in full in the proof assistant Lean. For $|S|=2$ it is Ore's theorem on Hamilton-connected graphs, and the bound $n+1$ is best possible for every $n\ge4$.
\end{abstract}

\section{Result}
Graphs are finite and simple, and $d(v)$ is the degree of $v$ in $G$.
\begin{theorem}\label{main}
Let $G$ be a graph on $n$ vertices such that
\begin{equation}\label{ore}
d(x)+d(y)\ge n+1\qquad\text{for all distinct nonadjacent }x,y .
\end{equation}
Then for every nonempty set $S\subseteq V(G)$ of even size there is a spanning tree $T$ of $G$ with $d_T(v)\in\{1,3\}$ for $v\in S$ and $d_T(v)=2$ for $v\notin S$.
\end{theorem}
Wang and Wu \cite{WW} proved this under the condition that $d(x)+d(y)\ge n+1$ holds for the nonadjacent pairs and also for all pairs in $S$. In particular it holds if every degree is at least $(n+1)/2$, which settled the nonempty cases of two conjectures of Liu and Wu \cite{LW}. They asked whether \eqref{ore} alone is enough \cite[Question 4.2]{WW}. The first public answer that I know of is the one in the repository \cite{P}, dated 26 December 2026, 05:15 UTC. Its proof uses Sections 2 and 3 of \cite{WW}, and some of its steps are checked in Lean. The proof below was found independently and is complete in itself. For $S=V(G)$ the tree is an odd spanning tree, see \cite{ZW}. For $S=\{x,y\}$ it is a Hamilton path from $x$ to $y$, so this case is Ore's theorem \cite{O}.

The number $n+1$ cannot be lowered. For $n\ge4$ take two disjoint nonempty complete graphs with $n-2$ vertices in all, and join two further adjacent vertices $x,y$ to everything. Two nonadjacent vertices have degree sum $n$. There is no Hamilton path from $x$ to $y$, because removing its ends leaves a path, and $G-x-y$ is not connected. So the theorem fails for $S=\{x,y\}$.

\paragraph{The proof.} We follow the plan of \cite{WW}: a tree that covers $W=V(G)\sm S$ and perhaps not all of $S$ is built from a path cover and then enlarged. Its insertion lemma, the counts and the exchange with two roots are used again here. What is missing under \eqref{ore} is the degree sum for two adjacent vertices of $S$. We get around this by choosing a leaf in advance. If the leaf is a vertex of $S$ of smallest degree, all pairs with a small degree sum can be hung on the tree, and the pairs left over satisfy the inequality again.

\paragraph{Notation.} A tree $U\subseteq G$ is \emph{admissible} if it has at least two vertices, contains $W$, has degree one or three at its vertices in $S$ and degree two at those in $W$. For a tree $U\subseteq G$ let $R=V(G)\sm V(U)$ be the set of omitted vertices and $r=|R|$. For $Q\subseteq V(G)$ let $d_Q(v)$ be the number of $G$-neighbors of $v$ in $Q$. For $y\in R$ put
\[ b_U(y)=\sum_{v\in N(y)\cap V(U)}(2-d_U(v)). \]
So a leaf of $U$ adjacent to $y$ counts $1$, a vertex of degree two counts $0$, and one of degree three counts $-1$.
\begin{lemma}[{\cite[Lemma 2.1]{WW}}]\label{insert}
Let $G$ satisfy \eqref{ore}, let $U\subseteq G$ be a tree, $p\in V(U)$ and $y\in R$. If $py\in E(G)$ or
\begin{equation}\label{ins}
d_R(p)+d_R(y)+b_U(y)<r+2,
\end{equation}
there is a tree $U'\subseteq G$ on $V(U)\cup\{y\}$ in which $y$ is a leaf, the degree of $p$ is $d_U(p)+1$ and all other degrees are as in $U$.
\end{lemma}
\begin{proof}
If $py$ is an edge, add it. Otherwise root $U$ at $p$. If some vertex $v$ with a child $u$ satisfies $vy,pu\in E(G)$, replace the edge $vu$ by $pu$ and add $vy$. Note that $v\ne p$. If there are no such $u,v$, the $G$-neighbors of $p$ in $V(U)$ and the children of the $G$-neighbors of $y$ in $V(U)$ form two disjoint sets that avoid $p$. A $G$-neighbor $v\in V(U)$ of $y$ has $d_U(v)-1$ children, so
\[ d(p)-d_R(p)+d(y)-d_R(y)-b_U(y)\le |V(U)|-1=n-r-1. \]
With \eqref{ore} for $p,y$ this contradicts \eqref{ins}.
\end{proof}

\section{An admissible tree with a prescribed leaf}
\begin{proposition}\label{leaf}
For every $z\in S$ there is an admissible tree in which $z$ is a leaf.
\end{proposition}
Fix $z$. Let $A=S\sm\{z\}$ and $X=W\cup\{z\}$, and let $m=|A|=n-|X|$. This number is odd. For $u\in X$ let $A(u)=N(u)\cap A$. Among the partitions of $X$ into vertex sets of disjoint paths of $G[X]$ in which $z$ is an end of its path, choose one with the smallest number $t$ of paths. A single vertex is a path.

\subsection*{One path}
Let $t=1$. We look for a Hamilton path of $G[X]$ with last vertex $z$ whose first vertex $x$ has a neighbor $a\in A$. Adding the edge $xa$ then gives the tree we need. Suppose there is no such path. If $u$ is the first vertex of a Hamilton path of $G[X]$ with last vertex $z$, all neighbors of $u$ lie in $X$, and \eqref{ore} gives
\begin{equation}\label{first}
d_X(u)+d_X(w)\ge n+1-m=|X|+1\qquad\text{for all }w\in X\sm\{u\}\text{ not adjacent to }u.
\end{equation}

\emph{There is such a path whose first vertex is adjacent to $z$.} Let $u=x_1,\dots,x_h=z$ be any such path. If $h=1$, then $z$ is isolated, and \eqref{ore} fails for $z$ and any vertex of $A$. Let $h\ge2$. If $uz$ is not an edge, \eqref{first} gives $d_X(z)+d_X(u)\ge h+1$. So there is an $i<h$ with $zx_i,ux_{i+1}\in E(G)$, and the path $x_i,\dots,x_1,x_{i+1},\dots,x_h$ starts at a neighbor of $z$.

\emph{Some $x\in X\sm\{z\}$ has a neighbor in $A$.} We have just seen that $X\ne\{z\}$. If the statement is false, take $a\in A$ and $w\in X\sm\{z\}$. Then $d(a)\le(m-1)+1$ and $d(w)\le|X|-1$, which contradicts \eqref{ore}.

Now let $c$ be the first vertex of a path as in the first statement and let $x$ be as in the second. Since $x\ne c,z$, the path has the form
\[ c=c_1,\dots,c_k,\;x,\;y_1,\dots,y_l=z\qquad(k,l\ge1). \]
We show that there is a Hamilton path of $G[X]$ from $x$ to $z$, which is a contradiction. If $cy_1$ is an edge, take $x,c_k,\dots,c_1,y_1,\dots,y_l$. Otherwise \eqref{first} gives $d_X(c)+d_X(y_1)\ge|X|+1$, so for $I=\{c_1,\dots,c_k,x\}$ or for $I=\{y_1,\dots,y_l\}$ we have $d_I(c)+d_I(y_1)\ge|I|+1$. Let $v_1,\dots,v_q$ be the vertices of this $I$ in the order of the path. Of the two vertices $c,y_1$ let $f$ be the one that is $v_1$, and $g$ the other one. There is an $i<q$ with $gv_i,fv_{i+1}\in E(G)$, because $f$ has all its neighbors in $I$ among $v_2,\dots,v_q$ and $g$ has at least $d_I(g)-1$ of its neighbors in $I$ among $v_1,\dots,v_{q-1}$, and $d_I(f)+d_I(g)-1\ge q$ is more than the number $q-1$ of possible values of $i$. If $f=c$, the path
\[ x=v_q,\dots,v_{i+1},v_1,\dots,v_i,y_1,\dots,y_l \]
goes from $x$ to $z$, and if $f=y_1$, so does
\[ x,c_k,\dots,c_1,v_i,\dots,v_1,v_{i+1},\dots,v_q=z. \]

\subsection*{The ends of a smallest cover}
From now on $t\ge2$. Give each path two \emph{marks}, one at each end. Both are at the same vertex if the path has only one, and then each of them can serve as the end at which the path is joined to another one. One mark at $z$ is set aside for good, and the other $2t-1$ marks are called free. If a path with more than one vertex contains $z$, its free mark is at the other end.
\begin{lemma}\label{ends}
Let $u$ and $v$ carry free marks of different paths. Then
\begin{equation}\label{two}
|A(u)|+|A(v)|\ge m+t.
\end{equation}
Consequently $t\le m$, $|A(u)|\ge t$ and $|A(u)\cap A(v)|\ge t$.
\end{lemma}
\begin{proof}
If $uv$ were an edge, it would join the two paths into one that still has $z$ as an end if it contains $z$. So $uv$ is not an edge, and by \eqref{ore} it is enough to show $d_X(u)+d_X(v)\le|X|-t+1$. For this we show that a path with $h$ vertices contains at most $h-1$ neighbors of $u$ and $v$ together, or $h$ if $z$ is one of its vertices.

Let the path of $u$ be $u=u_1,\dots,u_h$. If it contains $z$, then $z=u_h$. For $i<h$ the edges $vu_i,uu_{i+1}$ are not both present. For $i=1$ this holds because $uv$ is not an edge, and for $i>1$ the sequence $u_h,\dots,u_{i+1},u_1,\dots,u_i,v$ would continue along the path of $v$ and join the two paths. Also $vu_h$ is not an edge unless $u_h=z$ and $h>1$. Since $u$ is not adjacent to $u_1$, this gives the count. The path of $v$ is treated in the same way.

Let $b_1,\dots,b_h$ be a third path, with $b_1=z$ if it contains $z$. For $i<h$ the edges $ub_i,vb_{i+1}$ are not both present, because $b_1,\dots,b_i$ could be continued along the path of $u$, and $b_h,\dots,b_{i+1}$ along the path of $v$, so that two paths would replace three. In the same way $ub_h$ is not an edge, and $vb_1$ is not an edge unless $b_1=z$.

The last statements follow from \eqref{two}, because $|A(u)|,|A(v)|\le m$ and $|A(u)\cup A(v)|\le m$.
\end{proof}

\subsection*{Joining three components}
We now join the paths by new vertices from $A$. At any time we have a forest whose components are trees, each a union of some of the paths and of vertices of $A$. We \emph{use} a mark at $u$ by adding an edge from $u$ to a vertex of $A$. Two marks at the same vertex are always joined to different vertices of $A$. When all free marks are used, every vertex of $W$ has degree two and $z$ has degree one.

If three free marks in different components, at $u_1,u_2,u_3$, have a common neighbor in $A$ that is not yet in the forest, join it to $u_1,u_2,u_3$. This uses the three marks and makes one component out of three. Let $J$ be the set of the vertices of $A$ added in this way and $j=|J|$. There are now $t-2j$ components and $2t-1-3j$ free marks. A component without $z$ has at least two free marks and the one with $z$ at least one. This holds at the start and stays true, since $1+2+2-3=2$. Free marks in different components belong to different paths, so \eqref{two} applies to them.

As long as there are four components, another such step is possible. Otherwise take a free mark in each of four components. A vertex of $J$ lies in at most four of the four sets $A(u)$ and any other vertex of $A$ in at most two, so the sum of their sizes is at most $4j+2(m-j)=2m+2j$. By \eqref{two} it is at least $2(m+t)$, a contradiction since $j<t$.

We go on until there is one component, or two, or three for which no further step is possible.

\subsection*{One component}
Here $t=2j+1$. Add a new leaf from $A$ at every free mark, one after the other. In the end $j+(2t-1-3j)=t$ vertices of $A$ are in the tree. So at each step fewer than $t$ are, and Lemma \ref{ends} leaves a choice.

\subsection*{Two components}
Here $t=2j+2$ is even, so $m\ge t+1$. Choose free marks at $u$ and $v$, one in each component, and let $B=A(u)\cap A(v)$. The other free marks are $2t-1-3j-2=j+1$ in number. They belong to different paths, because every path has had a mark used or chosen by now: a path without a used mark is a component by itself. By \eqref{two} and $m\ge t+1$ at most one of their sets $A(\cdot)$ has only $t$ elements. Let $w$ carry the one with the smallest set. Choose $a\in A(w)\sm J$ and put $D=J\cup\{a\}$. Then $|D|=j+1<t\le|B|$.

\emph{Suppose there is an edge $px$ of $G$ with $p\in B\sm D$ and $x\in A\sm D$.} Join $p$ to $u$, $v$ and $x$, and $a$ to $w$. Add new leaves from $A$ at the other $j$ marks. In the end $(j+1)+2+j=t+1$ vertices of $A$ are used, and these $j$ marks have at least $t+1$ choices each, so this is possible. The tree is admissible.

\emph{Suppose there is no such edge.} Take any $p\in B\sm D$, join it to $u$ and $v$, join $a$ to $w$, and add new leaves at the other $j$ marks. Now $t$ vertices of $A$ are used. Only $p$ has a wrong degree, namely two, and $r=m-t\ge1$. Take any $y\in R$. We have $d_R(p)=0$. If $y\in B$, all its neighbors in $A$ lie in $D$, so $d_R(y)=0$, and only $a$ and $z$ can count positively in $b_U(y)$. So $d_R(y)+b_U(y)\le2$. If $y\notin B$, then $y$ has no neighbor in $B\sm D$, and at most $m-t-1$ vertices of $A\sm\{y\}$ lie outside $B$. Each of them adds at most one to $d_R(y)+b_U(y)$, and so do $a$ and $z$, while the vertices of $J$ have degree three and add at most zero. So $d_R(y)+b_U(y)\le m-t+1=r+1$. In both cases Lemma \ref{insert} applies to $p$ and $y$ and gives an admissible tree.

\subsection*{Three components}
Here $t=2j+3$. Let $u$ carry a free mark, and let $v,w$ carry free marks in the two other components. The sets $A(u)\cap A(v)$ and $A(u)\cap A(w)$ have at least $t$ elements each, and they have only elements of $J$ in common, because no further step is possible. Hence
\begin{equation}\label{wide}
|A(u)|\ge2t-j\ge t+3\qquad\text{for every free mark, at }u.
\end{equation}
Some component has two free marks, say at $u$ and $u'$, where $u=u'$ is allowed. Let $v,w$ carry free marks in the two others. Let $B_1=A(u)\cap A(v)$ and $B_2=A(u')\cap A(w)$. Again $|B_1|,|B_2|\ge t$ and $B_1\cap B_2\subseteq A(u)\cap A(v)\cap A(w)\subseteq J$. We shall join a vertex $p_1\in B_1\sm J$ to $u,v$ and a vertex $p_2\in B_2\sm J$ to $u',w$. This gives one tree. Both vertices need a third edge.

Start with $D=J$. If for some $i$ that has not been treated there is an edge $px$ with $p\in B_i\sm D$ and $x\in A\sm D$, let $p_i=p$, join $x$ to $p_i$ as a leaf, and add $p_i$ and $x$ to $D$. Repeat this as long as possible and let $\ell$ be the number of indices treated. For the others, no vertex of $B_i\sm D$ has a neighbor in $A\sm D$. If there is such an $i$, then $\ell\le1$, and
\[ |B_i\sm D|\ge t-j-\ell\ge2, \]
because $D=J$ if $\ell=0$, and if $\ell=1$, the vertex $p_{i'}$ of the treated index $i'$ is not in $B_i$. Choose $p_i\ne y_i$ in $B_i\sm D$. For different $i$ these pairs are disjoint. Keep the vertices $y_i$ out of the tree for the moment and add new leaves at the remaining $2t-1-3j-4$ free marks. Together with the vertices $y_i$ this takes $j+4+(2t-5-3j)=t+2$ vertices of $A$, so \eqref{wide} leaves a choice each time.

It remains to give a third edge to each $p_i$ that was not treated. We use Lemma \ref{insert} with $y=y_i$, first for one index and then for the other, if there are two. All omitted vertices lie in $A\sm D$, so $d_R(p_i)=d_R(y_i)=0$. Since $y_i$ has no neighbor in $A\sm D$, its neighbors in the tree that lie in $A$ belong to $D$. Of those only the $\ell$ leaves $x$ count positively in $b_U(y_i)$, and $z$ may do so too. Hence $b_U(y_i)\le\ell+1\le2<r+2$. The degrees at $D$ and at $z$ do not change in between. This proves Proposition \ref{leaf}.\qed

\section{Pairs with a small degree sum}
\begin{lemma}\label{low}
There is an admissible tree such that
\begin{equation}\label{inv}
d(x)+d(y)\ge n+1\qquad\text{for all distinct }x,y\in R.
\end{equation}
\end{lemma}
\begin{proof}
Let $z\in S$ have the smallest degree $d(z)$ in $S$ and take the tree of Proposition \ref{leaf}. We keep an admissible tree together with a leaf $a\in S$ such that $d(a)\le d(v)$ for all $v\in R$. At first $a=z$. Suppose two omitted vertices have degree sum at most $n$. Let $v\in R$ have the smallest degree in $R$. One of the two vertices is different from $v$, call it $w$, and $d(v)+d(w)\le n$. Then $d(a)+d(v)$ and $d(a)+d(w)$ are at most $n$ too, so $av$ and $aw$ are edges by \eqref{ore}. Add both. Now $a$ has degree three, $v$ and $w$ are leaves, and $v$ can take the place of $a$. The number of omitted vertices goes down, so this ends with \eqref{inv}.
\end{proof}

\section{Adding two vertices to a tree}
\begin{lemma}\label{pair}
Let $T\subseteq G$ be a tree with at least two vertices and let $y,z$ be distinct vertices outside $T$. Let $Y$ and $Z$ be the sets of their neighbors in $V(T)$. If $|Y|+|Z|\ge|V(T)|+2$, there is a tree $T'\subseteq G$ on $V(T)\cup\{y,z\}$ with one of these two properties.
\begin{enumerate}
\item[(i)] A leaf of $T$ has degree three in $T'$, $y$ and $z$ are leaves, and all other degrees are as in $T$.
\item[(ii)] One of $y,z$ has degree three in $T'$, the other is a leaf, and all other degrees are as in $T$.
\end{enumerate}
\end{lemma}
\begin{proof}
Suppose there is no such tree. Let $M=Y\cap Z$. No leaf of $T$ lies in $M$, since we could join $y$ and $z$ to it. So every vertex of $M$ has degree at least two in $T$.

If neither $Y$ nor $Z$ contains both ends of an edge of $T$, every edge of $T$ at a vertex of $M$ goes to $V(T)\sm(Y\cup Z)$. There are at least $2|M|$ such edges and they form a forest, so $2|M|\le|M|+|V(T)|-|Y\cup Z|$. This gives $|Y|+|Z|\le|V(T)|$, a contradiction.

By symmetry we may now assume that an edge $e$ of $T$ has both ends in $Z$. Subdivide $e$ by $z$, root the new tree $\hat T$ at $z$, and direct all edges away from the root.

\emph{No edge $p\to q$ of $\hat T$ has $p\in Y$ and $q\in Z$.} Otherwise replace $pq$ by $zq$ and join $y$ to $p$. Since $p\ne z$, the edge $zq$ is new. Then $z$ has degree three, $y$ is a leaf and all other degrees are as in $T$, which is (ii). With $y$ and $z$ exchanged, this says: if an edge of $T$ with both ends in $Y$ is subdivided by $y$, and $y$ is the root, then no edge goes from $Z$ to $Y$.

\emph{At most one edge of $\hat T$ goes from $M$ to $Y\sm Z$.} Suppose that $p_1\to q_1$ and $p_2\to q_2$ are two such edges, where $p_1$ is not farther from the root than $p_2$. Then $q_1\ne q_2$, and $p_1$ and $q_1$ are not among $q_2$ and its descendants. Both ends of $e$ are children of the root $z$, and $p_2\ne z$, so no end of $e$ is among $q_2$ and its descendants. So in $T$, the edge $p_1q_1$ is on the side of $p_2$ if $p_2q_2$ is removed. Both $p_1$ and $q_1$ are in $Y$. Subdivide $p_1q_1$ in $T$ by $y$ and take $y$ as the root. Then $p_2q_2$ is directed from $p_2\in Z$ to $q_2\in Y$, which we have excluded.

Every vertex of $M$ has degree at least two in $\hat T$ and is not the root, so it has a child. These children are different vertices of $T$. None of them is in $Z$ and at most one is in $Y$. So at least $|M|-1$ of them lie outside $Y\cup Z$, and
\[ |V(T)|\ge|Y\cup Z|+|M|-1=|Y|+|Z|-1, \]
a contradiction.
\end{proof}

\section{The spanning tree}
Among the admissible trees with \eqref{inv} let $T$ be one with the most vertices. Suppose that $T$ is not spanning. Let $L$ and $C$ be the sets of its vertices of degree one and three. The degree sum gives $|L|=|C|+2$, and $S$ is the disjoint union of $L$, $C$ and $R$. So $r$ is even, and $r\ge2$. There is no admissible tree on $V(T)$ and two vertices of $R$, because it would satisfy \eqref{inv} as well. In particular no leaf of $T$ has two neighbors in $R$.

For $y\in R$ let $B_y=N(y)\cap V(T)$ and $b_y=b_T(y)=d_L(y)-d_C(y)$. The next three steps are those of \cite[Section 3]{WW}, with \eqref{inv} in the place of their condition.

\paragraph{Step 1.} \emph{For every $y\in R$ we have}
\begin{equation}\label{six}
b_y\ge r+1-d_R(y)\ge2.
\end{equation}
The second inequality is clear. Suppose that $d_R(y)+b_y\le r$. If some leaf $a$ of $T$ has a neighbor $z\in R\sm\{y\}$, then $d_R(a)\le1$, and Lemma \ref{insert} joins $y$ to the tree as a leaf and raises the degree of $a$ to two. Adding $az$ gives an admissible tree with two more vertices, a contradiction. If there is no such leaf, take any leaf $a$ and any $z\in R\sm\{y\}$. Either $ay$ is an edge or $d_R(a)=0$, so again Lemma \ref{insert} applies to $a$ and $y$. Let $U$ be the new tree and $R'=R\sm\{y\}$. Then $d_{R'}(a)=0$, $d_{R'}(z)\le r-2$, and $b_U(z)\le1$, because $y$ is the only leaf of $U$ that can be adjacent to $z$ and the other vertices of $U$ have degree two or three. The sum is at most $r-1<|R'|+2$, so Lemma \ref{insert} also joins $z$ and raises the degree of $a$ to three, a contradiction.

\paragraph{Step 2.} \emph{We may assume that some $c\in R$ has no neighbor in $R$.} If $G[R]$ has no edge, this is clear. Suppose that $yz$ is an edge of $G[R]$. Then no edge of $T$ has both ends in $B_y$, since we could subdivide it by $y$ and join $z$ to $y$. The same is true for $B_z$. So the number $h_y$ of edges of $T$ without an end in $B_y$ is
\[ h_y=(n-r-1)-\sum_{v\in B_y}d_T(v)=n-r-1-2|B_y|+b_y, \]
where $|B_y|=d(y)-d_R(y)$. We add the same for $z$ and use \eqref{inv} and $d_R(y),d_R(z)\le r-1$:
\[ h_y+h_z\le b_y+b_z-2r-4+2d_R(y)+2d_R(z)\le b_y+b_z+2r-8. \]
Let $C_0$ be the set of vertices in $C$ without a neighbor in $R$. Every leaf has at most one neighbor in $R$, so
\[ \sum_{x\in R}b_x\le|L|-(|C|-|C_0|)=|C_0|+2. \]
With \eqref{six} for the $r-2$ vertices of $R$ other than $y,z$ we get
\[ |C_0|\ge b_y+b_z+2(r-2)-2\ge h_y+h_z+2. \]
Let $h_y\le h_z$, exchanging the names if necessary. Then $|C_0|>2h_y$. So some $c\in C_0$ is not an end of an edge counted by $h_y$. Since $c$ is not in $B_y$, all three neighbors of $c$ in $T$ lie in $B_y$. Replace $c$ in $T$ by $y$ with the same three neighbors. The new tree is admissible and has as many vertices as $T$. It omits $(R\sm\{y\})\cup\{c\}$, and $c$ has no neighbor in this set. By \eqref{ore} the pairs containing $c$ satisfy \eqref{inv}, and the other pairs did before. So we can take this tree for $T$.

\paragraph{Step 3.} Let $c\in R$ have no neighbor in $R$ and let $y\in R\sm\{c\}$. Then $d_R(y)\le r-2$, and by \eqref{ore}
\[ |B_c|+|B_y|\ge n+1-(r-2)=|V(T)|+3. \]
Lemma \ref{pair} gives a tree on $V(T)\cup\{c,y\}$. Its vertices of changed degree are a leaf of $T$, which is in $S$ and now has degree three, or none, and $c,y\in S$ have degrees one or three. So the tree is admissible, which is a contradiction. Hence $T$ is a spanning tree, and Theorem \ref{main} is proved.\qed

\section*{Proof in Lean}
Theorem \ref{main} has also been proved in full in the proof assistant Lean 4 with its library Mathlib. The statement there uses only definitions of Mathlib. The proof uses only the three standard axioms of Lean, and two further checkers, nanoda and con-ron, have accepted it. The files are at \url{https://github.com/ZackaryLoevseth/prescribed-odd-vertices-lean}.

\section*{Sources}
The question, admissible trees, Lemma \ref{insert}, the way of joining the paths and the counts in the last section are from \cite{WW}. The theorem was first made public in \cite{P}. I found that proof when the one given here and its Lean version were finished, and nothing here is taken from it.

\section*{Use of AI tools}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. OpenAI's GPT found the proof. Anthropic's Claude checked it, tested the theorem by computer on all graphs with at most nine vertices, and wrote the proof in Lean and this text. Google's Gemini reviewed the first proof and later this text, each in two parts. Every part had one deliberate error, and it found all four. It also stated Lemma \ref{pair} in this general form and gave the shorter argument for Step 1.

\end{document}